\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\cart}{\mathbin{\square}}
\newcommand{\Zajac}{Zaj{\fontencoding{T1}\selectfont\k{a}}c}

\title{Slow coloring of $k$-trees and of claw-free graphs}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{05C57, 05C15, 91A43, 91A46}
\keywords{slow-coloring game, sum-color cost, k-tree, claw-free graph, chromatic sum}

\begin{document}

\begin{abstract}
In every round of the slow-coloring game on a graph $G$, Lister marks some uncolored vertices and scores one point
for each of them, and Painter colors an independent set of marked vertices. The game ends when all vertices are colored,
and $s(G)$ is the score under optimal play. Mahoney, Puleo and West proved that among the trees with $n$ vertices the star
has the smallest value and the path the largest. They conjectured that among the $k$-trees with $n$ vertices the join of $K_k$ and
$n-k$ isolated vertices has the smallest value and the $k$-th power of the path the largest. We show that both bounds are
false for every $k\ge2$. For $n=k+3$ these two graphs are the only $k$-trees, and their values are in the wrong order. This
already follows from theorems in the same paper. The upper bound also fails for every $n\ge k(k+2)$ that is not a multiple
of $k+1$, except possibly when $k$ is odd and $n\equiv\pm1$ modulo $k+1$. The lower bound also fails whenever $n-k\ge3$ is a
triangular number: some $k$-tree then has a value that is smaller by $k-1$. What is left of the upper bound is the question
whether $s(T)\le(k+2)n/2$ for every $k$-tree $T$ with $n$ vertices. We also show that $s(G)$ is the chromatic sum of $G$ for
every claw-free graph $G$, with a variant of the argument of Graves for powers of paths. This proves three conjectures of Mahoney
and Rose on rook graphs.
\end{abstract}

\maketitle

\section{Introduction}

The \emph{slow-coloring game} is played by Lister and Painter on a finite graph $G$. In every round Lister marks a nonempty
set $M$ of uncolored vertices and scores $|M|$ points. Painter then colors a subset of $M$ that is independent in $G$. The
game ends when all vertices are colored. Lister wants a high score and Painter a low one, and $s(G)$ is the score when both
play optimally. The game was introduced by Mahoney, Puleo and West \cite{MPW}, who call $s(G)$ the \emph{sum-color cost} of
$G$. Colored vertices play no further role, and coloring nothing does not help Painter. So
\begin{equation}\label{eq:rec}
s(G)=\max_{\emptyset\ne M\subseteq V(G)}\Bigl(|M|+\min_{I}s(G-I)\Bigr),
\end{equation}
where $I$ runs through the nonempty independent subsets of $M$ \cite[Proposition 1.1]{MPW}.

We write $t_m=m(m+1)/2$ for the triangular numbers and $\tau(x)$ for the largest integer $m\ge0$ with $t_m\le x$ (in \cite{MPW} this is $u_x$). On the
complete graph $K_m$ Painter colors one vertex in each round, so $s(K_m)=t_m$. The graph with $r$ vertices and no edges is
$\Kbar_r$, and the \emph{join} $G\vee H$ arises from disjoint copies of $G$ and $H$ by adding all edges between them.

A \emph{$k$-tree} is a graph that arises from $K_k$ by adding vertices one at a time, where the neighbors of a new vertex
are $k$ vertices that form a clique in the graph so far. The $1$-trees are the trees. Two $k$-trees with $n$ vertices take the
place of the star and of the path: the \emph{star-like} one is $K_k\vee\Kbar_{n-k}$, and the \emph{path-like} one is the
power $P_n^k$ of the path, with vertices $1,\dots,n$, where $i$ and $j$ are adjacent when $1\le|i-j|\le k$.

Among the trees with $n$ vertices the star has the smallest value and the path the largest \cite[Theorem 1.9]{MPW}. The
authors conjectured that this generalizes.

\begin{conjecture}[Mahoney, Puleo and West {\cite[Conjecture 1.11]{MPW}}]\label{conj:mpw}
For every $k\ge1$ and every $k$-tree $T$ with $n$ vertices
\[
s(K_k\vee\Kbar_{n-k})\le s(T)\le s(P_n^k).
\]
\end{conjecture}

The same paper has a formula for each side. The first is a theorem \cite[Theorem 1.10]{MPW}, and the second is conjectured
right after Conjecture~\ref{conj:mpw} and was proved by Graves \cite[Theorems 2.8 and 3.14]{Graves}:
\begin{align}
s(K_k\vee\Kbar_r)&=r+t_k+k\,\tau(r),\label{eq:star}\\
s(P_n^k)&=q\,t_{k+1}+t_r,\qquad\text{where } n=q(k+1)+r \text{ and } 0\le r\le k.\label{eq:path}
\end{align}
Graves adds that the entire conjecture remains unproven. For $n=k+3$ and $k\ge2$, \eqref{eq:star} gives $(k+2)(k+3)/2$ for the
left side of Conjecture~\ref{conj:mpw}, and \eqref{eq:path} gives $(k+1)(k+2)/2+3$ for the right side. The left side is larger
by $k-1$. So the conjecture contradicts the authors' own formulas, and it is false for every $k\ge2$. The conjectured formula \eqref{eq:path} is not even needed for this: $P_{k+3}^k$ has no
three pairwise nonadjacent vertices, and \cite[Theorem 1.6]{MPW} gives the same value for it. We have not found this remark in the literature.

\begin{theorem}\label{thm:small}
Let $k\ge2$. Up to isomorphism there are exactly two $k$-trees with $k+3$ vertices, the star-like and the path-like one, and
\[
s(K_k\vee\Kbar_3)=\frac{(k+2)(k+3)}2,\qquad s(P_{k+3}^k)=\frac{(k+1)(k+2)}2+3.
\]
The first number is larger by $k-1$, so for $n=k+3$ both bounds in Conjecture~\ref{conj:mpw} are false.
\end{theorem}

For $n\le k+2$ there is only one $k$-tree with $n$ vertices, so these are the smallest counterexamples. For $k=2$ the two graphs
have five vertices and the values $10$ and $9$ (Figure~\ref{fig:small}). Neither bound can be saved by leaving out small $n$.

\begin{theorem}\label{thm:upper}
Let $k\ge2$.
\begin{enumerate}
\item[\textup{(a)}] If $n=a(k+1)+b(k+3)$ with integers $a,b\ge0$ that are not both $0$, then some $k$-tree $T$ with $n$ vertices has
$s(T)\ge(k+2)n/2$. If $n$ is not a multiple of $k+1$, this is larger than $s(P_n^k)$.
\item[\textup{(b)}] The upper bound in Conjecture~\ref{conj:mpw} is false for every $n\ge k(k+2)$ that is not a multiple of $k+1$,
except possibly when $k$ is odd and $n\equiv\pm1$ modulo $k+1$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:lower}
Let $k\ge2$, $u\ge2$ and $n=k+t_u$. Let $L_{k,u}$ be the $k$-tree that arises from $K_k\vee\Kbar_{t_u-1}$ by adding one vertex and
joining it to $k-1$ vertices of $K_k$ and to one vertex of $\Kbar_{t_u-1}$. Then
\[
s(L_{k,u})=t_{k+u}-(k-1)\qquad\text{and}\qquad s(K_k\vee\Kbar_{n-k})=t_{k+u}.
\]
So the lower bound in Conjecture~\ref{conj:mpw} is false for every $n$ for which $n-k\ge3$ is a triangular number.
\end{theorem}

For $u=2$ this is Theorem~\ref{thm:small} again, because $L_{k,2}$ is $P_{k+3}^k$. For $k=2$ the first values of $n$ are $5$, $8$, $12$, $17$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85, every node/.style={circle, draw, fill=black!20, inner sep=0pt, minimum size=2.2mm}]
  \begin{scope}
    \node (a) at (0,0.9) {};
    \node (b) at (0,-0.9) {};
    \node (x) at (-0.9,0) {};
    \node (y) at (0.8,0) {};
    \node (z) at (1.6,0) {};
    \draw (a)--(b) (a)--(x)--(b) (a)--(y)--(b) (a)--(z)--(b);
  \end{scope}
  \begin{scope}[xshift=3.2cm]
    \node (p1) at (0,-0.9) {};
    \node (p2) at (0.8,0.9) {};
    \node (p3) at (1.6,-0.9) {};
    \node (p4) at (2.4,0.9) {};
    \node (p5) at (3.2,-0.9) {};
    \draw (p1)--(p2)--(p3)--(p4)--(p5) (p1)--(p3)--(p5) (p2)--(p4);
  \end{scope}
  \begin{scope}[xshift=8.9cm]
    \node (a) at (0,0.9) {};
    \node (b) at (0,-0.9) {};
    \node (x) at (-0.9,0) {};
    \node (w) at (-1.4,0.9) {};
    \node (y1) at (0.8,0) {};
    \node (y2) at (1.6,0) {};
    \node (y3) at (2.4,0) {};
    \node (y4) at (3.2,0) {};
    \draw (a)--(b) (a)--(x)--(b) (a)--(y1)--(b) (a)--(y2)--(b) (a)--(y3)--(b) (a)--(y4)--(b) (x)--(w)--(a);
  \end{scope}
\end{tikzpicture}
\caption{The two $2$-trees with five vertices. The star-like one (left) has value $10$, the path-like one (middle) has value $9$.
The $2$-tree $L_{2,3}$ (right) has eight vertices and value $14$. The star-like $2$-tree with eight vertices has value $15$.}
\label{fig:small}
\end{figure}

The proof of Theorem~\ref{thm:upper} needs only that the left side of \eqref{eq:star} is at least the right side, and that the left side of \eqref{eq:path} is at most the right side. The
latter is the harder part of the theorem of Graves. The argument gives more, and we include it in this form. A graph is \emph{claw-free} if no vertex
has three pairwise nonadjacent neighbors; line graphs are an example. The \emph{chromatic sum} $\Sigma(G)$, which \cite{MPW} credits to Kubicka \cite{Kubicka}, is the smallest value of $\sum_{v}c(v)$ over all proper
colorings $c$ of $G$ with positive integers.

\begin{theorem}\label{thm:claw}
If $G$ is claw-free, then $s(G)=\Sigma(G)$.
\end{theorem}

For every graph $s(G)\ge\Sigma(G)$, because Lister can mark all uncolored vertices in every round \cite[Theorem 2.2]{MPW}. So the theorem says that on a claw-free graph Lister has
no better strategy than this one. For graphs without three pairwise nonadjacent vertices this is \cite[Theorem 2.7]{MPW}. On other graphs there can be a better strategy, for instance on the claw itself, the star
with three leaves, where $s=6$ and the chromatic sum is $5$. So a graph $G$ is claw-free if and only if $s(H)=\Sigma(H)$ for every induced subgraph $H$ of $G$.

Mahoney and Rose \cite{MR} recently proved $s(G)=\Sigma(G)$ for Ferrers rook graphs with at most three rows and conjectured it for all of them. These graphs are defined in Section~\ref{sec:claw}. They are claw-free, so Theorem~\ref{thm:claw} proves
Conjectures 3.10, 3.11 and 3.12 of \cite{MR} (Corollary~\ref{cor:rook}).

Sections~\ref{sec:lemmas} to~\ref{sec:lower} contain the proofs. Section~\ref{sec:questions} has a table of small cases and says what is left of the conjecture.

\section{Two lemmas}\label{sec:lemmas}

We use three simple facts without further mention; for the first two see \cite[Observations 1.4 and 1.3]{MPW}. If $H$ is a subgraph of $G$, then $s(H)\le s(G)$. If
$G_1$ and $G_2$ are disjoint subgraphs of $G$, then $s(G)\ge s(G_1)+s(G_2)$, because Lister can play on one after the other. If $G$ is
the disjoint union of $G_1$ and $G_2$, then equality holds, because Painter can answer on both separately. In particular
$s(\Kbar_r)=r$.

By \emph{total} we mean the points that Lister gets in the current round and in the rest of the game.

\begin{lemma}\label{lem:join}
For every graph $H$ and every $j\ge0$ we have $s(K_j\vee H)\le s(H)+t_j+j\,\tau(s(H))$.
\end{lemma}

\begin{proof}
Let $\varphi(x)=x+1+\tau(x)$. This function is increasing. We first show $s(K_1\vee H)\le\varphi(s(H))$ by induction on the number of
vertices of $H$. If $H$ has no vertices, both sides are $1$. Let $z$ be the vertex of $K_1$, let $S=s(H)$ and $v=\tau(S)$, so
$t_v\le S<t_{v+1}$. Lister marks $M$. Let $m$ be the number of marked vertices of $H$.

If $z\in M$ and $m\le v$, Painter colors $z$, and the total is at most $m+1+S\le\varphi(S)$.

Otherwise $m\ge1$. By \eqref{eq:rec}, applied to $H$, there is a nonempty independent set $I$ of marked vertices of $H$ with
$m+s(H-I)\le S$. Painter colors it. Let $S'=s(H-I)$. By induction the rest of the game is worth at most $\varphi(S')$. If $z\notin M$, the
total is at most $m+S'+1+\tau(S')\le S+1+v=\varphi(S)$. If $z\in M$, then $m\ge v+1$, so
$S'\le S-v-1<t_{v+1}-(v+1)=t_v$ and $\tau(S')\le v-1$. The total is at most $m+1+S'+1+(v-1)\le S+1+v=\varphi(S)$.

For $t_v\le x<t_{v+1}$ we have $t_{v+1}\le\varphi(x)<t_{v+1}+v+1<t_{v+2}$, so $\tau(\varphi(x))=\tau(x)+1$. If we apply the case $j=1$ now $j$ times, we get
the bound $S+\sum_{i=0}^{j-1}(1+v+i)=S+t_j+jv$.
\end{proof}

\begin{lemma}[{\cite[Theorem 1.10]{MPW}}]\label{lem:star}
$s(K_k\vee\Kbar_r)=r+t_k+k\,\tau(r)$ for all $k,r\ge0$. In particular $s(K_k\vee\Kbar_{t_u})=t_{k+u}$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:join} with $H=\Kbar_r$ shows that the value is not larger. For the other direction let $u=\tau(r)$. Since $r-t_u$ of the vertices of $\Kbar_r$ can be split off
and are worth one point each, it is enough to show $s(K_k\vee\Kbar_{t_u})\ge t_u+t_k+ku=t_{k+u}$. We use induction on $k+u$. For $k=0$ or $u=0$ the graph is
$\Kbar_{t_u}$ or $K_k$. Let $k,u\ge1$. Lister marks all vertices of $K_k$ and $u$ others. If Painter colors a vertex of $K_k$, then
$K_{k-1}\vee\Kbar_{t_u}$ remains. If not, at least $t_u-u=t_{u-1}$ vertices of $\Kbar_{t_u}$ remain, together with $K_k$. In both cases
the rest is worth at least $t_{k+u-1}$, and the total is at least $k+u+t_{k+u-1}=t_{k+u}$.
\end{proof}

\section{The smallest case}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
The only $k$-tree with $k+1$ vertices is $K_{k+1}$, and the only one with $k+2$ vertices is $K_{k+2}$ minus an edge $xy$. Let $C$ be the set
of the other $k$ vertices. A clique with $k$ vertices in this graph is either $C$, or it consists of $x$ or $y$ and of $k-1$ vertices of $C$. If a new vertex
$z$ is joined to $C$, we get $K_k\vee\Kbar_3$. Otherwise we may assume that $z$ is joined to $x$ and to all vertices of $C$ except $c$. Then
$xy$, $yz$ and $zc$ are the only pairs of nonadjacent vertices. In $P_{k+3}^k$ these pairs are $\{2,k+3\}$, $\{k+3,1\}$ and $\{1,k+2\}$, so
the graph is $P_{k+3}^k$. It does not have three pairwise nonadjacent vertices, so it is not isomorphic to $K_k\vee\Kbar_3$.

By Lemma~\ref{lem:star} with $u=2$ we have $s(K_k\vee\Kbar_3)=t_{k+2}$.

In $P_{k+3}^k$ the vertices $1,\dots,k+1$ form a clique, and so do $k+2$ and $k+3$. Hence $s(P_{k+3}^k)\ge t_{k+1}+t_2=t_{k+1}+3$. For the other
direction we join the vertices $1$ and $k+3$ as well. Now $\{1,k+2\}$ and $\{2,k+3\}$ are the only pairs of nonadjacent vertices. Let
$H_{p,q}$ be the complete graph with $2p+q$ vertices minus $p$ disjoint edges, so its vertices form $p$ pairs of nonadjacent vertices and there
are $q$ single vertices. We have to show $s(H_{2,k-1})\le t_{k+1}+t_2$. In general
\[
s(H_{p,q})\le t_{p+q}+t_p .
\]
This is \cite[Lemma 2.6]{MPW}. The proof is by induction on the number of vertices. Lister marks $M$.

If both vertices of some pair are marked, Painter colors them. Then $|M|\le 2p+q$, and $H_{p-1,q}$ remains. The total is at most
$(p+q)+p+t_{p+q-1}+t_{p-1}=t_{p+q}+t_p$.

Otherwise, if a single vertex is marked, Painter colors it. Then $|M|\le p+q$, and $H_{p,q-1}$ remains. The total is at most
$p+q+t_{p+q-1}+t_p=t_{p+q}+t_p$.

Otherwise $M$ consists of one vertex from each of at most $p$ pairs. Painter colors one of them, and its partner becomes a single vertex. So $|M|\le p$, and
$H_{p-1,q+1}$ remains. The total is at most $p+t_{p+q}+t_{p-1}=t_{p+q}+t_p$.

The difference of the two values is $t_{k+2}-t_{k+1}-3=k-1$.
\end{proof}

\section{Claw-free graphs}\label{sec:claw}

\begin{proof}[Proof of Theorem~\ref{thm:claw}]
We have to show $s(G)\le\Sigma(G)$. Let $c$ be a proper coloring of $G$ with positive integers. We show $s(G)\le\sum_vc(v)$ by induction on the number of
vertices. Let Lister mark $M$. It is enough to find a nonempty independent set $I\subseteq M$ and a proper coloring $c'$ of $G-I$ with positive
integers such that
\begin{equation}\label{eq:pay}
|M|+\sum_{v\notin I}c'(v)\le\sum_{v}c(v).
\end{equation}
Then Painter colors $I$, and since $G-I$ is claw-free as well, the total is at most $\sum_vc(v)$.

\emph{Level} $d$ is the set of all vertices $v$ with $c(v)=d$. Painter goes through the levels from the highest one down to level~$1$. On the way some
marked vertices begin to \emph{move} down. Each of them either stops on a lower level or moves until the end. At the beginning no vertex is moving. When
Painter comes to level $d$, let $A$ be the set of the vertices that are moving, and let $B$ be level $d$. We will see that $A$ is
independent. So is $B$. Since $G$ is claw-free, every vertex has at most two neighbors in $A$ and at most two in $B$. So in the
bipartite graph formed by the edges between $A$ and $B$ every component is a path or a cycle whose vertices
alternate between $A$ and $B$. Painter does the following with each component $D$.
\begin{enumerate}
\item[\textup{(a)}] If $D\cap B$ is not empty and all its vertices are marked, the vertices of $D\cap A$ stop on level~$d$.
\item[\textup{(b)}] Otherwise the vertices of $D\cap A$ pass level $d$ and move on, and the marked vertices of $D\cap B$ are \emph{skipped}.
\end{enumerate}
After that, all marked vertices of level $d$ that were not skipped begin to move.

\emph{The moving vertices are always independent.} Suppose that this is true for $A$ when Painter comes to level $d$. Afterwards the moving
vertices are those that passed level $d$, which are in $A$, and some of $B$. If $v\in A$ passed level $d$ and $x\in B$ is a marked neighbor
of $v$, then both are in the same component, (b) was applied to it, and $x$ was skipped.

Let $I$ be the set of the vertices that are moving at the end. It is an independent subset of $M$. For a vertex $v$ that stopped, let $c'(v)$ be
the level on which it stopped. For a vertex $v$ that never moved, let $c'(v)=c(v)$.

\emph{$I$ is not empty.} When Painter comes to the highest level that contains marked vertices, no vertex is moving. So these marked vertices are not skipped, and
they begin to move. Among all vertices that ever move let $v$ be one with the smallest $c(v)$. If $v$ stopped on a level $d<c(v)$, then by
(a) some vertices of level $d$ would begin to move. So $v\in I$.

\emph{$c'$ is a proper coloring of $G-I$.} Let $x$ and $y$ be adjacent vertices outside $I$ with $c'(x)=c'(y)=d$. They did not both stop on level
$d$, because the moving vertices are independent. Since $c$ is proper, one of them, say $x$, stopped on level $d$, and $y$ is a vertex of level $d$ that never
moved. Then $x$ and $y$ were in the same component when Painter came to level $d$, and (a) was applied to it. So $y$ was marked and
not skipped, and it began to move, a contradiction.

\emph{Proof of \eqref{eq:pay}.} Put $c'(v)=0$ for $v\in I$. A vertex $v$ that moved passed exactly $c(v)-c'(v)-1$ levels. Consider a component $D$ in case (b) on level $d$. If
$D\cap B$ is not empty, at least one of its vertices is not marked, and $|D\cap B|\le|D\cap A|+1$. So at most $|D\cap A|$
vertices of $D$ are skipped, and all vertices of $D\cap A$ pass level $d$. Hence on each level the number of skipped vertices is at most
the number of vertices that pass it. Summed over all levels, the number of skipped vertices is at most the sum of $c(v)-c'(v)-1$ over all vertices $v$ that moved. Every marked
vertex was skipped or moved, so $|M|$ is at most the sum of $c(v)-c'(v)$ over the same vertices, and this is \eqref{eq:pay}.
\end{proof}

This is a variant of Graves's proof of \eqref{eq:path}. Graves puts $c(v)$ tokens on each vertex $v$ of $P_n^k$, and Painter pays Lister
with them \cite[Chapter 3]{Graves}. The only property of the graph that is needed is that a vertex has at most two neighbors in an independent set.

\begin{corollary}[Graves {\cite[Theorems 2.8 and 3.14]{Graves}}]\label{cor:path}
Equation \eqref{eq:path} holds for all $k,n\ge1$.
\end{corollary}

\begin{proof}
Of three neighbors of a vertex $i$ of $P_n^k$ two are on the same side of $i$. They differ by less than $k$, so they are adjacent. Hence $P_n^k$ is
claw-free. If we color the vertices $1,2,3,\dots$ with $1,\dots,k+1,1,\dots,k+1$ and so on, we get a proper coloring with sum $q\,t_{k+1}+t_r$. On the other
hand, $P_n^k$ contains $q$ copies of $K_{k+1}$ and one of $K_r$ that are pairwise disjoint.
\end{proof}

The vertices of the \emph{rook graph} $K_m\cart K_n$ are the squares of a board with $m$ rows and $n$ columns. Two squares are adjacent if they are in
the same row or in the same column. A \emph{Ferrers rook graph} is the subgraph induced by the squares of a Ferrers diagram. We write $H\cart K_n$ for the
Cartesian product.

\begin{corollary}\label{cor:rook} The following statements, which Mahoney and Rose stated as Conjectures 3.10, 3.11 and 3.12 in \cite{MR}, are true.
\begin{enumerate}
\item[\textup{(a)}] (Conjecture 3.12) $s(G)=\Sigma(G)$ for every Ferrers rook graph $G$.
\item[\textup{(b)}] (Conjecture 3.11) If $H$ is a graph with $m$ vertices and $n\ge m$, then $s(H\cart K_n)=\Sigma(H\cart K_n)=m\,t_n$. In particular this holds
for $K_m\cart K_n$ (Conjecture 3.10).
\end{enumerate}
\end{corollary}

\begin{proof}
All neighbors of a square are in its row or in its column. So of three neighbors two are adjacent, and rook graphs and their induced subgraphs are claw-free.
This gives (a). For (b), color the square in row $i$ and column $j$ of $K_m\cart K_n$ with the number in $\{1,\dots,n\}$ that is congruent to $i+j$ modulo $n$. As $m\le n$, this
is a proper coloring, and every color is used $m$ times. So $s(K_m\cart K_n)=\Sigma(K_m\cart K_n)\le m\,t_n$. The graph $H\cart K_n$ is a subgraph of $K_m\cart K_n$ and contains
$m$ disjoint copies of $K_n$. So $m\,t_n\le\Sigma(H\cart K_n)\le s(H\cart K_n)\le m\,t_n$.
\end{proof}

Only the statements about $s$ are new here. Mahoney and Rose note the value $m\,t_n$ of $\Sigma(K_m\cart K_n)$ after their Conjecture 3.10, and the project AFTD has published a formal
proof of $\Sigma(H\cart K_n)=m\,t_n$ in Lean \cite{AFTD}. For $m\le3$ and $n\ge3$ part (b) is a result of Mahoney and Rose \cite{MR}.

\section{The upper bound}

\begin{lemma}\label{lem:glue}
If $T_1,\dots,T_m$ are $k$-trees, then some $k$-tree with $|V(T_1)|+\dots+|V(T_m)|$ vertices contains disjoint copies of $T_1,\dots,T_m$.
\end{lemma}

\begin{proof}
It is enough to do this for two $k$-trees. Let $x_1,\dots,x_k$ be a clique in $T_1$, and let $y_1,\dots,y_k$ be the clique from which $T_2$ is built. We
begin with $T_1$ and add $y_1,\dots,y_k$ in this order. We join $y_i$ to $x_i,\dots,x_k$ and to $y_1,\dots,y_{i-1}$. These are $k$ vertices, and they form a clique, because $y_j$ with $j<i$ is adjacent
to $x_j,\dots,x_k$. In the end $y_1,\dots,y_k$ form a clique, and we can add the other vertices of $T_2$ as in the construction of $T_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The $k$-trees $K_{k+1}$ and $K_k\vee\Kbar_3$ have $k+1$ and $k+3$ vertices and the values $t_{k+1}=(k+2)(k+1)/2$ and $t_{k+2}=(k+2)(k+3)/2$. In both cases the value is
$(k+2)/2$ times the number of vertices. If $n=a(k+1)+b(k+3)$, we take $a$ copies of the first and $b$ copies of the second. Lemma~\ref{lem:glue} gives a $k$-tree $T$
with $n$ vertices and $s(T)\ge(k+2)n/2$. Let $r$ be the remainder of $n$ modulo $k+1$. By \eqref{eq:path}, which holds by Corollary~\ref{cor:path},
\begin{equation}\label{eq:gap}
s(P_n^k)=\frac{(k+2)(n-r)}2+\frac{r(r+1)}2=\frac{(k+2)n}2-\frac{r(k+1-r)}2 .
\end{equation}
For $r\ne0$ this is smaller than $(k+2)n/2$. This proves (a).

For (b) let $n\ge k(k+2)$ and $r\ne0$. For coprime integers $x,y\ge1$ every integer from $(x-1)(y-1)$ on is $ax+by$ with integers $a,b\ge0$. If $k$ is even, $k+1$ and $k+3$ are coprime, and
every integer from $k(k+2)$ on has the form $a(k+1)+b(k+3)$. If $k$ is odd, $(k+1)/2$ and $(k+3)/2$ are coprime, and every even integer from $(k^2-1)/2$ on has this form. So (a) covers these cases. Only the case remains in which $k$ and $n$ are odd. Then $r$ is odd,
and we have to consider $r\notin\{1,k\}$. The number $n-1$ is even and at least $(k^2-1)/2$, so by (a) there is a $k$-tree with $n-1$ vertices and a value of at least $(k+2)(n-1)/2$. We
add one vertex and get a $k$-tree $T$ with $n$ vertices and $s(T)\ge(k+2)(n-1)/2+1=(k+2)n/2-k/2$. By \eqref{eq:gap}
\[
s(T)-s(P_n^k)\ge\frac{r(k+1-r)-k}2=\frac{(r-1)(k-r)}2>0. \qedhere
\]
\end{proof}

\section{The lower bound}\label{sec:lower}

For $a\ge1$ let $T(a)$ be the tree with the $a+2$ vertices $c,w,l_1,\dots,l_a$ in which $c$ is adjacent to $l_1,\dots,l_a$ and $w$ is adjacent to $l_1$ only. The graph
$L_{k,u}$ of Theorem~\ref{thm:lower} is $K_{k-1}\vee T(t_u-1)$: the vertex $c$ and the vertices of $K_{k-1}$ form the $K_k$, and $w$ is the added vertex. For $k=1$ it would be
the tree $T(t_u-1)$, which has the same value as the star with as many vertices. Puleo and West \cite[Theorem 1.3]{PW} noted that for trees with $n\ge4$ vertices such ties occur only if
$n-1$ or $n-2$ is a triangular number.

\begin{lemma}\label{lem:tree}
$s(T(a))\le a+3+\tau(a-1)$ for every $a\ge1$.
\end{lemma}

Equality holds by the formula of Puleo and West for trees \cite[Theorem 1.2]{PW}. We prove the part that we need.

\begin{proof}
We use induction on $a$. Let $v=\tau(a-1)$, so $a\le t_{v+1}$. Lister marks $M$. Let $y$ be the number of marked vertices among $l_1,\dots,l_a$. Painter has two answers.

\emph{First answer, if $c$ is marked.} Painter colors $c$, and also $w$ if $w$ is marked. If $w$ was marked, $a$ isolated vertices remain, with value $a$. If not, the edge $l_1w$ and
$a-1$ isolated vertices remain, with value $a+2$. So the total is at most $a+3+v$ if $c,w\in M$ and $|M|\le v+3$, and also if $c\in M$, $w\notin M$ and $|M|\le v+1$.

\emph{Second answer.} Painter colors all marked vertices among $l_1,\dots,l_a$, and also $w$ if $w$ is marked and $l_1$ is not. Let $\gamma=1$ if $c$ is marked and
$\gamma=0$ if not, and define $\omega$ in the same way for $w$. By Lemma~\ref{lem:star} a star with $b$ leaves has the value $b+1+\tau(b)$.
\begin{enumerate}
\item[\textup{(i)}] If $l_1$ is marked, a star with $a-y$ leaves and the isolated vertex $w$ remain. The total is $(y+\gamma+\omega)+(a-y+1+\tau(a-y))+1=a+2+\gamma+\omega+\tau(a-y)$.
\item[\textup{(ii)}] If $w$ is marked and $l_1$ is not, a star with $a-y$ leaves remains. The total is $a+2+\gamma+\tau(a-y)$.
\item[\textup{(iii)}] If neither $l_1$ nor $w$ is marked, $T(a-y)$ remains. If $y\ge1$, the total is at most $a+3+\gamma+\tau(a-y-1)$ by induction.
\end{enumerate}

If $c$ is not marked, Painter gives the second answer. In case (i) we have $y\ge1$, and the total is at most $a+3+\tau(a-1)$. In case (ii) it is at most
$a+2+\tau(a)\le a+3+\tau(a-1)$. In case (iii) we have $y\ge1$, and the total is at most $a+3+\tau(a-2)$.

If $c$ and $w$ are marked and $|M|\ge v+4$, Painter gives the second answer. Then $y\ge v+2$, so $a-y\le t_{v+1}-(v+2)=t_v-1$ and $\tau(a-y)\le v-1$. By (i) and (ii) the total is at most
$a+4+(v-1)=a+3+v$.

If $c$ is marked, $w$ is not, and $|M|\ge v+2$, Painter gives the second answer. Then $y\ge v+1$. In case (i) the total is $a+3+\tau(a-y)\le a+3+v$. In
case (iii) we have $a-y-1\le t_{v+1}-(v+2)=t_v-1$, so the total is at most $a+4+(v-1)=a+3+v$.
\end{proof}

\begin{lemma}\label{lem:marked}
Let $u\ge2$, $T=T(t_u-1)$, and let $M$ be a set of $u+1$ vertices of $T$. Then there is a nonempty independent set $I\subseteq M$ with $s(T-I)\le t_u-1$, or $u\ge3$ and there is
a nonempty independent set $I\subseteq M$ such that $T-I$ is isomorphic to a subgraph of $T(t_{u-1}-1)$.
\end{lemma}

\begin{proof}
If $c,w\in M$, let $I=\{c,w\}$. Then $T-I$ consists of $t_u-1$ isolated vertices.

Otherwise $M$ contains $y\ge u$ of the vertices $l_1,\dots,l_{t_u-1}$. Let $I$ be the set of these. We have $t_u-1-y\le t_{u-1}-1$. If $l_1\in I$, then $T-I$ consists of a star with
at most $t_{u-1}-1$ leaves and of the isolated vertex $w$. Since $\tau(t_{u-1}-1)=u-2$, its value is at most $(t_{u-1}-1)+1+(u-2)+1=t_u-1$. If $l_1\notin I$, then $T-I$ is
$T(t_u-1-y)$ with $1\le t_u-1-y\le t_{u-1}-1$. This is possible only for $u\ge3$, and $T-I$ is isomorphic to a subgraph of $T(t_{u-1}-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
The value of $K_k\vee\Kbar_{t_u}$ is $t_{k+u}$ by Lemma~\ref{lem:star}.

\emph{Lower bound for $L_{k,u}$.} The graph contains three disjoint parts: the edge $l_1w$, the graph $K_k\vee\Kbar_{t_{u-1}}$ formed by the $K_k$ and $t_{u-1}$ of the vertices $l_2,\dots,l_{t_u-1}$, and the other
$(t_u-2)-t_{u-1}=u-2$ of these vertices. So
\[
s(L_{k,u})\ge3+t_{k+u-1}+(u-2)=t_{k+u}-(k+u)+(u+1)=t_{k+u}-(k-1).
\]

\emph{Upper bound for $L_{k,u}$.} We show
\[
s\bigl(K_j\vee T(t_u-1)\bigr)\le t_{u+j+1}-j\qquad(j\ge0,\ u\ge2)
\]
by induction on $j+u$. The case $j=k-1$ is the claim. For $j=0$ the inequality is Lemma~\ref{lem:tree}, because $\tau(t_u-2)=u-1$ and
$(t_u-1)+3+(u-1)=t_{u+1}$. Let $j\ge1$ and $T=T(t_u-1)$. Lister marks $M$. Let $m$ be the number of marked vertices of $T$. We
use $t_{u+j+1}-j=t_{u+1}+t_j+ju$.

\emph{Case 1: some vertex of $K_j$ is marked, and $m\le u$.} Painter colors a marked vertex of $K_j$. By induction the total is at most
$(j+u)+t_{u+j}-(j-1)=t_{u+j+1}-j$.

\emph{Case 2: no vertex of $K_j$ is marked, or $m\ge u+2$.} By \eqref{eq:rec}, applied to $T$, there is a nonempty independent set $I$ of marked vertices of $T$
with $m+s(T-I)\le s(T)\le t_{u+1}$. Painter colors it. Let $S=s(T-I)$. By Lemma~\ref{lem:join} the rest of the game is worth at most $S+t_j+j\,\tau(S)$. If no vertex of $K_j$ is marked, then
$S<t_{u+1}$ and $\tau(S)\le u$, and the total is at most $m+S+t_j+ju\le t_{u+1}+t_j+ju$. If $m\ge u+2$, then $S\le t_{u+1}-(u+2)=t_u-1$ and $\tau(S)\le u-1$, and the total is at most
$(j+m)+S+t_j+j(u-1)\le t_{u+1}+t_j+ju$.

\emph{Case 3: some vertex of $K_j$ is marked, and $m=u+1$.} Painter colors the set $I$ that Lemma~\ref{lem:marked} gives for the marked vertices of $T$. If $S=s(T-I)\le t_u-1$, then $\tau(S)\le u-1$, and
by Lemma~\ref{lem:join} the total is at most $(j+u+1)+(t_u-1)+t_j+j(u-1)=t_{u+1}+t_j+ju-1$. Otherwise $u\ge3$, and what remains is isomorphic to a subgraph of $K_j\vee T(t_{u-1}-1)$. By induction the total is
at most $(j+u+1)+t_{u+j}-j=t_{u+j+1}-j$.
\end{proof}

\section{Small cases and questions}\label{sec:questions}

Table~\ref{tab:small} comes from a computation of $s(T)$ for all $k$-trees with $2\le k\le6$ and at most $12$ vertices.

\begin{table}[ht]
\caption{The number of $k$-trees with $n$ vertices up to isomorphism, the smallest and the largest value of $s$ on them, and the values of
the star-like and of the path-like $k$-tree.}
\label{tab:small}
\centering\small
\begin{tabular}{clrrrrrrrr}
\toprule
$k$ & $n$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
2 & number of $2$-trees & 2 & 5 & 12 & 39 & 136 & 529 & 2171 & 9368\\
  & smallest value & 9 & 11 & 12 & 14 & 16 & 17 & 18 & 20\\
  & star-like & 10 & 11 & 12 & 15 & 16 & 17 & 18 & 21\\
  & path-like & 9 & 12 & 13 & 15 & 18 & 19 & 21 & 24\\
  & largest value & 10 & 12 & 13 & 16 & 18 & 20 & 22 & 24\\
\midrule
3 & number of $3$-trees & & 2 & 5 & 15 & 58 & 275 & 1505 & 9003\\
  & smallest value & & 13 & 16 & 17 & 19 & 22 & 23 & 24\\
  & star-like & & 15 & 16 & 17 & 21 & 22 & 23 & 24\\
  & path-like & & 13 & 16 & 20 & 21 & 23 & 26 & 30\\
  & largest value & & 15 & 16 & 20 & 21 & 25 & 26 & 30\\
\midrule
4 & number of $4$-trees & & & 2 & 5 & 15 & 64 & 331 & 2150\\
  & smallest value & & & 18 & 21 & 23 & 25 & 28 & 30\\
  & star-like & & & 21 & 22 & 23 & 28 & 29 & 30\\
  & path-like & & & 18 & 21 & 25 & 30 & 31 & 33\\
  & largest value & & & 21 & 22 & 25 & 30 & 31 & 36\\
\midrule
5 & number of $5$-trees & & & & 2 & 5 & 15 & 64 & 342\\
  & smallest value & & & & 24 & 27 & 30 & 32 & 35\\
  & star-like & & & & 28 & 29 & 30 & 36 & 37\\
  & path-like & & & & 24 & 27 & 31 & 36 & 42\\
  & largest value & & & & 28 & 29 & 31 & 36 & 42\\
\midrule
6 & number of $6$-trees & & & & & 2 & 5 & 15 & 64\\
  & smallest value & & & & & 31 & 34 & 38 & 40\\
  & star-like & & & & & 36 & 37 & 38 & 45\\
  & path-like & & & & & 31 & 34 & 38 & 43\\
  & largest value & & & & & 36 & 37 & 39 & 45\\
\bottomrule
\end{tabular}
\end{table}

\emph{The upper bound.} In the table every value is at most $(k+2)n/2$. For infinitely many $n$ this would be best possible, by Theorem~\ref{thm:upper}(a).

\begin{question}\label{q:upper}
Is $s(T)\le(k+2)n/2$ for every $k$-tree $T$ with $n$ vertices? Is $s(G)\le(k+2)n/2$ even for every $k$-degenerate graph $G$ with $n$ vertices?
\end{question}

A graph is $k$-degenerate if each of its nonempty subgraphs has a vertex of degree at most $k$. For $k=1$ the answer is yes \cite[Theorem 1.9]{MPW}. For $k$-degenerate graphs the best bound that we know of is due to Gutowski, Krawczyk, Maziarz,
West, \Zajac{} and Zhu \cite[Corollary 1.3]{GKMWZZ}. It is $(3k+4)n/4$ for even $k$ and $(3k+3)n/4$ for odd $k$. For $k$-trees with even $k$ part (c) of the same corollary is slightly better, because a $k$-tree has a proper
coloring with $k+1$ colors in which every cycle has at least three colors. Mahoney, Puleo and West note that disjoint copies of $K_{k+1}$ have the value $(k+2)n/2$, and they describe the
bound $2n$ for outerplanar graphs as conjectured optimal \cite[Section 1]{MPW}. Since an outerplanar graph with $n\ge2$ vertices is a subgraph of a $2$-tree with $n$ vertices, that bound is contained in the case $k=2$ of the first question. (Planar graphs need not be
$3$-degenerate, so the bound $5n/2$ that the authors mention for planar graphs is not a special case.) By computation the answer to the second question is yes for
$k=2$, $3$, $4$ and $n\le10$. By Theorem~\ref{thm:claw} it is yes for claw-free graphs. A $k$-degenerate graph has a proper coloring with the colors $1,\dots,k+1$, and if we permute the
colors in all possible ways, the average of the sums is $(k+2)n/2$. So $\Sigma(G)\le(k+2)n/2$.

For $k$-trees the question is what is left of the upper bound in Conjecture~\ref{conj:mpw}. If $n$ is a multiple of $k+1$, then $s(P_n^k)=(k+2)n/2$, and the two bounds agree. Conversely, suppose that the
upper bound in the conjecture is true for all multiples of $k+1$, and let $T$ be a $k$-tree with $n$ vertices. By Lemma~\ref{lem:glue} some $k$-tree with $(k+1)n$ vertices contains $k+1$ disjoint copies of $T$. So
$(k+1)s(T)\le(k+2)(k+1)n/2$, and $s(T)\le(k+2)n/2$.

For $k=2$ Theorem~\ref{thm:upper} and Table~\ref{tab:small} show that the upper bound in Conjecture~\ref{conj:mpw} is false for $n=5$ and for every $n\ge8$ that is not a multiple of $3$, and that it is true for $n=6$, $7$, $9$ and $12$.
For odd $k$ and $n\equiv\pm1$ modulo $k+1$ we do not know in general whether the upper bound in Conjecture~\ref{conj:mpw} is true. In Table~\ref{tab:small} these are the cases $k=3$, $n=7,9,11$ and $k=5$, $n=11$,
and there it is. For $k\ge4$ Theorem~\ref{thm:upper} also leaves out some other $n<k(k+2)$ that are not multiples of $k+1$. In Table~\ref{tab:small} the upper bound is false for some of
them ($k=4$, $n=8$) and true for others ($k=4$, $n=9$).

\emph{The lower bound.} In the table the lower bound for $k=2$ and $k=3$ fails only if $n-k$ is a triangular number, and then the smallest value is the one in Theorem~\ref{thm:lower}. For $k=4$, $5$ and $6$ it fails also if $n-k-1\ge3$ is a triangular
number. For large $k$ it fails for many more $n$, because the two sides of the conjecture contradict each other: by \eqref{eq:star} and \eqref{eq:path} we have
\[
s(K_k\vee\Kbar_r)-s(P_{k+r}^k)=k\,(\tau(r)-1)-\frac{(r-1)(r-2)}2\qquad(1\le r\le k+2),
\]
and for every $r\ge3$ this is positive if $k>(r-1)(r-2)/2$.

\begin{question}
Which $k$-trees with $n$ vertices have the smallest value? For $k=2$, is the star-like one among them whenever $n-2$ is not a triangular number?
\end{question}

\section{Computations}

The proofs of Theorems~\ref{thm:small} to~\ref{thm:claw} do not use a computer. The Python programs and the data are ancillary files, and all programs, also those in C, are in the repository
\url{https://github.com/dylanireland/slow-coloring-k-trees}. The programs \file{verify.py} and \file{second\_check.py} need no other packages and run for
less than a minute.
\begin{itemize}
\item \file{verify.py} knows only the rules of the game. It computes $s(G)$ from \eqref{eq:rec} for all sets of uncolored vertices. With this it checks Theorem~\ref{thm:small} for $k\le6$, examples for Theorems~\ref{thm:upper}
and~\ref{thm:lower} with up to $12$ vertices, Theorem~\ref{thm:claw} for all claw-free graphs with at most $6$ vertices, and the columns $n\le9$ of Table~\ref{tab:small}. It reads the $k$-trees from \file{ktrees.json} and
checks that the list is complete.
\item \file{second\_check.py} shares no code with it. It computes the values by a search from the full graph downwards, computes $s(L_{k,u})$ for $k\le5$ and $u\le6$ by counting vertices that play the same part, and lets
Painter play the strategies in the proofs of Theorems~\ref{thm:lower} and~\ref{thm:claw} against many or all moves of Lister.
\item The folder \file{search} of the repository has the C programs behind Table~\ref{tab:small} and the test of Question~\ref{q:upper}, with their output. They got the $k$-trees with $n+1$ vertices from those with $n$ vertices by adding a vertex in all possible ways,
and isomorphic copies were removed with nauty \cite{McKP}. For each of the $30$ lists the sum of $n!/|\mathrm{Aut}(T)|$ is the number $\binom nk\bigl(k(n-k)+1\bigr)^{n-k-2}$ of labeled $k$-trees that Beineke and Pippert \cite{BP}
found, so no $k$-tree is missing. Every $k$-degenerate graph with $n\ge k$ vertices is a subgraph of one with $kn-t_k$ edges and $n$ vertices. For Question~\ref{q:upper} the program took these from nauty's lists of all graphs. The same program confirmed Theorem~\ref{thm:claw} for the $7885$ claw-free
graphs with at most $9$ vertices and for the $26389$ connected ones with $10$ vertices. All this takes about three minutes on two cores of a desktop computer.
\end{itemize}

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}